\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{LinkBlue}{RGB}{0,45,105}
\usepackage[colorlinks=true,allcolors=LinkBlue,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={An Integral Criterion for Gaps in Sum-Free Sequences},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\renewenvironment{abstract}{\par\small{\centering\bfseries\abstractname\par}\setlength{\leftskip}{2.5em}\setlength{\rightskip}{2.5em}\ignorespaces}{\par}

\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{An Integral Criterion for Gaps in Sum-Free Sequences}
\author{Samuel Korsky}
\date{September 22, 2026}

\begin{document}
\maketitle
\begin{abstract}
In a sum-free sequence, no term is a sum of two or more distinct earlier terms. Erd\H{o}s asked how small its gaps $\Delta_n=a_{n+1}-a_n$ can be. For nondecreasing slowly varying $F\ge1$, we prove that an infinite example with $\Delta_n=O(nF(n))$ exists exactly when $\int^\infty dx/(xF(x))$ converges. In that case one can arrange $\Delta_n\asymp nF(n)$.

If bounded gaps recur, the least possible exponent in a uniform bound $\Delta_n=O(n^\gamma)$ is $\gamma=(1+\sqrt{13})/2$. At this exponent infinitely many gaps can equal one.
\end{abstract}

\section{Introduction}

An increasing sequence $A=(a_n)_{n\ge1}$ of positive integers is \emph{sum-free} if none of its terms is a sum of two or more distinct earlier terms. The powers of two give a simple example. Each exceeds the sum of its predecessors, and its gap to the next power equals the power itself.

Erd\H{o}s asked how small the gaps $\Delta_n=a_{n+1}-a_n$ can be. In particular, can $\Delta_n<n$ hold for all sufficiently large $n$? His question is recorded as Problem~876 in Bloom's catalogue \cite{Bloom,Er98}.

The question grew out of Erd\H{o}s's 1962 proof that every sum-free sequence has asymptotic density zero \cite{Er62}. Density zero forces unbounded gaps but gives no rate.

In his 1998 account Erd\H{o}s reported a construction of Graham with gaps at most $n^{1+o(1)}$ \cite{Er98}. Deshouillers, Erd\H{o}s and Melfi later published a construction with $a_n\sim n^{3+\eta}$ for every fixed $\eta>0$ \cite{DEM}. In particular, consecutive terms can have ratio tending to one.

\L uczak and Schoen brought the density question close to the square-root scale \cite{LS}. Writing $A(x)=|A\cap[1,x]|$, they proved that every sum-free sequence has $A(x)\ll\sqrt{x\log x}$ for arbitrarily large $x$. For each $\eta>0$ they also constructed one with $A(x)\gg_\eta\sqrt{x}/(\log x)^{1/2+\eta}$ for all large $x$.

Erd\H{o}s's question asks for a bound on each gap. A 2026 manuscript communicated by Price claims $\limsup_n\Delta_n/n=\infty$ \cite{Price}. Our first theorem places this linear case within an exact criterion.

Let $F\ge1$ be nondecreasing on a half-line $[x_0,\infty)$, with $x_0\ge1$. We say that $F$ is \emph{slowly varying} if $F(cx)/F(x)\to1$ for every fixed $c>0$. Set $G(x)=xF(x)$.

\begin{theorem}[Integral criterion]\label{thm:integral}
If $\int_{x_0}^\infty dx/G(x)$ diverges, then every infinite sum-free sequence satisfies
\[ \limsup_{n\to\infty}\frac{\Delta_n}{G(n)}=\infty. \]
If the integral converges, there is an infinite sum-free sequence with $\Delta_n\asymp G(n)$.
\end{theorem}

For $F=1$ this answers Erd\H{o}s's specific question. Even $O(n\log n)$ gaps are impossible. Yet for every $\delta>0$ there is a sequence whose gaps lie between two fixed positive multiples of $n(\log n)^{1+\delta}$. The same test decides all the iterated-logarithm refinements at this boundary.

What if we also require a bounded gap to occur infinitely often? This forces a larger exponent in any uniform upper bound.

\begin{theorem}[Recurring bounded gaps]\label{thm:bounded}
Let $\gamma=(1+\sqrt{13})/2$. If an infinite sum-free sequence has $\liminf_{n\to\infty}\Delta_n<\infty$, then $\limsup_{n\to\infty}\Delta_n/n^\gamma>0$.

Conversely, there is a sum-free sequence with $\Delta_n=O(n^\gamma)$ and infinitely many gaps equal to one. More generally, for any prescribed nonempty finite set $P\subset\Z$, one can meet the same bound with infinitely many translates of $P$ occurring as consecutive terms.
\end{theorem}

\emph{Notation.} Write $\Sigma(B)$ for the sums of finite subsets of $B$, including the empty sum, and $\norm{t}$ for the distance from $t$ to the nearest integer. We use $\ll$ and $O(\cdot)$ for an upper bound up to a constant, and $\asymp$ for bounds in both directions.

For each $\eta>0$ and all sufficiently large $y\ge x$, slow variation gives
\begin{equation}\label{eq:slow} F(y)/F(x)\le 2^\eta (y/x)^\eta. \end{equation}
Indeed, $F(2x)\le2^\eta F(x)$ eventually. Iteratating up to the first $2^jx\ge y$ then gives the result. Also $G(n+c)\sim G(n)$ for each fixed integer $c$, so renumbering a tail preserves the gap bounds.

\section{The construction when the integral converges}\label{sec:choice}

We use the rotation construction of Deshouillers, Erd\H{o}s and Melfi and of \L uczak and Schoen \cite{DEM,LS}. Suppose the fractional part $\{a_n\alpha\}$ lies in $(w_n,2w_n)$, where $w_n$ is nonincreasing and $2\sum_n w_n<1$. Any two earlier fractional parts add to more than $2w_n$, and even the sum of all the fractional parts is less than one. Taking fractional parts therefore rules out a representation of $a_n$ as the sum of previous terms.

Take $\alpha=(\sqrt5-1)/2$. Its convergent denominators are Fibonacci numbers, with successive ratio at most two. Let $u_n$ be the largest such denominator at most $G(n)$. Then $G(n)/2\le u_n\le G(n)$. Since $1/G$ decreases, convergence of the integral gives $\sum_n1/G(n)<\infty$ and hence $\sum_n1/u_n<\infty$.

To make the next choice, we use a spacing property of a convergent $p/u$. For $0\le k<u$, the point $k\alpha$ lies within $1/u$ of $kp/u$ on the circle \cite{Khinchin}. The latter points form a grid of spacing $1/u$, so the former have maximum gap at most $3/u$. The same holds after translation. Thus the rotations of any $u$ consecutive integers meet every open interval of length greater than $3/u$.

Discard a finite initial segment so that $8\sum 1/u_n<1$. Starting the first search at zero, choose each term to satisfy
\[ u_n<a_n-a_{n-1}\le2u_n,\qquad \frac{4}{u_n}<\{a_n\alpha\}<\frac{8}{u_n}. \]
The first condition leaves $u_n$ consecutive candidates. The interval in the second has length $4/u_n$, so one of those candidates works.

Taking $w_n=4/u_n$ gives sum-freeness by the opening observation. The search bounds give $\Delta_n\asymp u_{n+1}\asymp G(n)$, since $G(n+1)\sim G(n)$.

\section{The obstruction when the integral diverges}\label{sec:obstruction}

We set the odd-indexed terms aside and show that if the gaps are too small, the subset sums of the even-indexed terms contain every sufficiently large multiple of some integer $D$. In particular, they represent the difference between two odd-indexed terms in the same residue class. To obtain these subset sums we need information about irrational rotations and about residues.

\subsection{Irrational rotations}

\begin{lemma}\label{lem:irr}
Suppose $\int^\infty dt/G(t)=\infty$ and $(x_n)$ is an increasing sequence of integers with $x_{n+1}-x_n\le K G(n)$ eventually. For every irrational $\theta$ we have $\sum_n\norm{x_n\theta}=\infty$.
\end{lemma}

\begin{proof}
Let $q<Q$ be successive convergent denominators of $\theta$. Write $q\theta=p+\xi$, so $1/(q+Q)<|\xi|<1/Q$ \cite{Khinchin}. We first show that any block of $L=\lceil\sqrt{Q/q}\rceil$ terms with successive gaps at most $Q/8$ contributes $\gg1/q$ to the sum.

If even one term in the block has distance to the nearest integer at least $1/(8q)$, the claim follows. Otherwise write $e_i=x_i\theta-z_i$, where $z_i$ is the nearest integer. For a gap $h=x_{i+1}-x_i$, the quantity
\[ q(e_{i+1}-e_i)-h\xi=hp-q(z_{i+1}-z_i) \]
is an integer of absolute value less than $1/4+1/8$, hence it vanishes. Thus $q\mid h$ and $e_{i+1}-e_i=h\xi/q$. The errors all move in one direction, by at least $|\xi|>1/(2Q)$ per step.

Pair the first error with the last, the second with the penultimate, and so on. The sum of the absolute values in each pair is at least the distance between them. This gives $\sum |e_i|\ge\lfloor L^2/4\rfloor/(2Q)\gg1/q$ for the block.

We next locate a run of indices where this estimate applies. Take $K\ge1$. For each sufficiently large $Q$, choose the largest power of two $N$ for which $8KG(2N)\le Q$. The gaps on $[N,2N)$ are then at most $Q/8$.

Maximality gives $Q<8KG(4N)\le32KNF(Q)$, since $4N\le Q$. Hence $N\gg_K Q/F(Q)$, which grows faster than $\sqrt Q$. There are therefore $\gg N/L$ disjoint blocks of length $L$, giving
\[ \sum_{N\le i<2N}\norm{x_i\theta}\gg \frac{N}{Lq}\gg_K \frac{\sqrt{Q/q}}{F(Q)}. \]
The integral between the same two denominators is controlled by this sum. Indeed, \eqref{eq:slow} with $\eta=1/2$ gives
\[ \int_q^Q\frac{dt}{tF(t)}\ll \frac{1}{F(Q)}\int_q^Q\sqrt{Q/t}\cdot\frac{dt}{t}\le\frac{2\sqrt{Q/q}}{F(Q)}. \]
Each index interval $[N,2N)$ is used only a bounded number of times. Its denominators $Q$ all lie between $8KG(2N)$ and $8KG(4N)$, whose ratio tends to two, and convergent denominators at least double every two steps. Summing over successive pairs $(q,Q)$ now proves the lemma.
\end{proof}

\subsection{Residues and subset sums}

We now use a counting argument of Erd\H{o}s \cite{Er62}. Let $(w_i)$ be sum-free and write $s_j=w_1+\cdots+w_j$, with $s_0=0$. For $r<n$, the $r+1$ translates
\[ s_j+\{w_{r+1},\ldots,w_n\},\qquad 0\le j\le r, \]
are disjoint. A collision would make one later term the sum of another and a nonempty set of the first $r$ terms.

All these translates lie in $[1,w_n+s_r]$. Counting their elements gives $(r+1)(n-r)\le w_n+s_r$. Since $r\le w_r$ and $s_r\le rw_r$, it follows that
\begin{equation}\label{eq:packing} 4w_r\le n \quad\Longrightarrow\quad w_n\ge rn/2. \end{equation}

For an infinite set $X$ write $e_X(d)=|\{x\in X:d\nmid x\}|$. Two elementary facts explain why only finitely many moduli will need our attention.

\begin{lemma}\label{lem:residue}
If $\Sigma(X)$ misses a residue modulo $k$, then it misses a residue modulo some divisor $d>1$ of $k$ with $e_X(d)\le d-2$.

If $X=(x_j)$ is sum-free and $x_j\le j^{2+o(1)}$, there are only finitely many $d$ with $e_X(d)\le d$.
\end{lemma}

\begin{proof}
Let $S$ be the image of $\Sigma(X)$ in $\Z/k\Z$. If $S$ misses a residue, divide out by its stabilizer, the subgroup of translations preserving $S$. In the resulting cyclic group of order $d>1$, the image of $S$ is still proper, and only the zero translation preserves it.

Start with the empty sum and adjoin the terms of $X$ one at a time. Each term nonzero modulo $d$ enlarges the set of subset sums obtained so far. Otherwise translation by that term would preserve the current set and every later one, since each is a union of translates of the current set. The size starts at one and ends at most $d-1$. Thus $e_X(d)\le d-2$.

For the finiteness assertion, suppose $e_X(d)\le d$. List the multiples of $d$ in $X$, divided by $d$, as $w_1<w_2<\cdots$. This sequence is sum-free. At most $d$ terms were omitted, so $w_j\le x_{j+d}/d$. In particular $d\le w_d\le d^{1+o(1)}$ as $d$ grows.

Take $n=4w_d$. By \eqref{eq:packing}, $w_n\ge dn/2\ge2d^2$. On the other hand, $n=d^{1+o(1)}$, so $w_n\le x_{n+d}/d\le d^{1+o(1)}$. These bounds rule out arbitrarily large $d$.
\end{proof}

\subsection{A forbidden sum}

We use the completeness theorem of Bergelson and Simmons \cite[Main Theorem~2.1]{BS}. Let $B_1,B_2,B_3,C$ be pairwise disjoint sets of positive integers. Suppose that in each $B_i=(b_j)$ we eventually have $b_{j+1}\le\sum_{\ell\le j}b_\ell$.

The set $C$ must satisfy two conditions. Its nonempty subset sums must represent every residue for every modulus, and $\sum_{c\in C}\norm{c\theta}$ must diverge for every irrational $\theta$. Under these hypotheses, the subset sums of $B_1\cup B_2\cup B_3\cup C$ contain every sufficiently large integer.

\begin{proof}[Proof of the divergent half of Theorem~\ref{thm:integral}]
Suppose to the contrary that $A$ is sum-free and $\Delta_n=O(G(n))$. Write $X=(a_{2j})$ for the even-indexed terms. Summing the gap bound gives $a_n\ll n^2 F(n)=n^{2+o(1)}$. By Lemma~\ref{lem:residue} there is a largest $D$ with $e_X(D)\le D$, since $D=1$ qualifies.

Let $W=(w_j)$ consist of the multiples of $D$ in $X$, divided by $D$. It is still sum-free, and eventually $w_j=a_{2(j+c)}/D$ for a fixed $c$, since only finitely many terms were omitted.

The choice of $D$ ensures that $\Sigma(W)$ represents every residue for every modulus. Otherwise Lemma~\ref{lem:residue} would give $d>1$ with $e_W(d)\le d-2$, and hence
\[ e_X(Dd)=e_X(D)+e_W(d)\le D+d-2\le Dd. \]
This contradicts the maximality of $D$.

To form $C$, start with every fourth term $Y=(w_{4j})$. By Lemma~\ref{lem:residue}, only finitely many $d>1$ have $e_Y(d)\le d$. For each, choose from $W$ a finite set whose subset sums represent all residues modulo $d$. Let $E$ be an initial segment of $W$ containing all these choices, and take $C=E\cup Y$.

If $\Sigma(C)$ missed any residue, the lemma would give a missing residue modulo some $d>1$ with $e_Y(d)\le e_C(d)\le d-2$. The set $E$ already covers this $d$. The zero residue also has a nonempty representation modulo any $k$. Among the $k+1$ partial sums of any $k$ terms of $C$, including the initial zero, two agree modulo $k$.

Each index class of $W$ modulo four has gaps $O(G(j))$, since its gaps eventually span eight original gaps divided by $D$. Lemma~\ref{lem:irr} applied to $Y\subset C$ gives the irrational-rotation condition.

For $B_1,B_2,B_3$ take the other three index classes beyond $E$. In each, $b_j\ge j$ and $b_{j+1}-b_j=O(G(j))=o(j^2)$. Thus $b_{j+1}-b_j\le\sum_{\ell<j}b_\ell$ eventually, as required.

The four sets partition $W$. The completeness theorem gives every sufficiently large integer in $\Sigma(W)$, hence every sufficiently large multiple of $D$ in $\Sigma(X)$. Choose two odd-indexed terms $u<v$ in the same residue class modulo $D$, with $v-u$ sufficiently large. Adding $u$ to a representation of $v-u$ by even-indexed terms contradicts sum-freeness.
\end{proof}

\section{Recurring bounded gaps}\label{sec:bounded}

\subsection{The lower bound}

The exponent in Theorem~\ref{thm:bounded} comes from balancing two estimates. If $\Delta_n=o(n^c)$ for $c>1$, then $a_r=o(r^{c+1})$. Take $r=\lfloor n^{1/(c+1)}\rfloor$. Eventually $4a_r\le n$, so \eqref{eq:packing} gives $a_n\gg rn\asymp n^{1+1/(c+1)}$.

To dominate a gap of size $o(n^c)$ by the sum of earlier terms, it suffices to have $a_n\gg n^{c-1}$. The two exponents agree at the positive solution of
\begin{equation}\label{eq:gamma} \gamma=2+\frac{1}{\gamma+1}. \end{equation}

\begin{proof}
Assume $\Delta_n=o(n^\gamma)$, so $a_n\gg n^{\gamma-1}$ by the estimate above. If bounded gaps recur, some fixed integer $d$ occurs infinitely often as $a_{n+1}-a_n$. We will use pairs $(x,x+d)$ to form a long arithmetic progression of subset sums. For a related use of repeated differences, see Fan \cite[Lemma~6.1]{Fan}.

Keep infinitely many such pairs for which both the left index $n\bmod 3$ and the residue $x\bmod d$ are fixed. Denote the latter by $t$. The pairs are disjoint and leave an entire index class modulo three unused.

From this unused class we want subset sums divisible by $d$. In each successive block of $d^2$ terms choose $d$ in the same residue class modulo $d$. Their sum is $d b_j$, where the integer $b_j$ lies between the first and last terms of the block. The blocks are disjoint.

It follows that $b_j\gg j^{\gamma-1}$. Two adjacent blocks span only a fixed number of original gaps, so $b_{j+1}-b_j=o(j^\gamma)$. Since $\sum_{i<j}b_i\gg j^\gamma$, eventually $b_{j+1}\le\sum_{i\le j}b_i$.

The subset sums of the $b_j$ consequently have bounded gaps, say at most $H$. To see this, adjoining $b_{j+1}$ gives the union of the old subset sums and their translate by $b_{j+1}$. Once $b_{j+1}\le\sum_{i\le j}b_i$, the intervals from the least to the greatest element of these two sets overlap. The largest gap in the union therefore cannot grow.

Choose $k\ge\max(2,H)$ with $k\equiv1\pmod d$ and take $k$ of the retained pairs. Let $T$ be the sum of their left endpoints. Choosing one member of each pair gives the whole progression
\[ T,\ T+d,\ \ldots,\ T+kd,\qquad T\equiv kt\equiv t\pmod d. \]
Adding $d$ times the subset sums of the $b_j$ covers every sufficiently large integer congruent to $t$ modulo $d$. Indeed, intervals of $k+1$ consecutive integers starting at successive subset sums overlap.

A sufficiently large left endpoint $x$ is therefore a sum of distinct terms from the chosen pairs and the unused index class. The representation uses at least $k\ge2$ terms, contradicting sum-freeness.
\end{proof}

\subsection{A construction attaining the bound}

Each stage begins with a translate of the prescribed pattern $P$. A block of terms in a single residue class then prepares the sequence for the next insertion.

\begin{proof}
Translate $P$ so that $\min P=0$, and start with a single term greater than $\max P$ and at least two. Let $N$ be the number of terms at the start of a stage and $S$ their sum. We maintain $S\ll_P N^\gamma$ so that a jump of size $S$ respects the desired gap bound.

Append $S+1+P$. Each inserted term exceeds the old total, and two inserted terms sum to more than the largest. A sum using one earlier inserted term and any old terms is also impossible, since every positive old subset sum exceeds $\max P$.

Let $m$ be one plus the total sum after the insertion, and put $q=4m$. Start the block with $1+q,1+2q,\ldots,1+mq$. From the last of these take $m$ steps of size $h=q\lceil m^{\gamma-1}\rceil$. Let $T$ be the sum of these first $2m$ block terms. To finish the stage, continue in steps of $q$, stopping before $T$.

Every block term is $1\bmod q$ and exceeds $m-1$, the total before the block began. A representation would therefore use $r\ge1$ earlier block terms and an old subset sum $0\le t<m$. Reducing modulo $q$ gives $r+t\equiv1\pmod q$.

If $r+t=1$, the sum consists of a single earlier term. Otherwise $r\ge q+1-t>2m$. The first $2m$ block terms already sum to $T$, above every term in the block. This proves sum-freeness.

It remains to bound the gaps and the new total. The $m$ steps of size $h\asymp m^\gamma$ end at $O(m^{\gamma+1})$ and contribute a sum of order $m^{\gamma+2}$, so $T\asymp m^{\gamma+2}$. Filling the block up to $T$ adds order $T/q$ terms. The full block therefore has $L\asymp m^{\gamma+1}$ terms, each below $T$.

By \eqref{eq:gamma}, the total at the end of the stage is
\[ O(LT)=O\bigl(L^{2+1/(\gamma+1)}\bigr)=O(L^\gamma). \]
This restores the required bound on the total, with a constant independent of the stage.

The steps of size $h$ occur after at least $m$ block terms. All other new gaps are $O_P(m)=O_P(S)=O_P(N^\gamma)$. Hence $\Delta_n=O_P(n^\gamma)$ throughout. The inserted sets are consecutive translates of $P$. Taking $P=\{0,1\}$ gives gaps of one infinitely often.
\end{proof}

\end{document}